\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,fancyhdr,xcolor}
\usepackage[hidelinks,pdftitle={Two radii for a perturbed finite maximum},pdfauthor={Atsuo Sadahiro}]{hyperref}
\definecolor{ink}{HTML}{143750}\definecolor{teal}{HTML}{116860}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}\newtheorem{prop}[thm]{Proposition}
\newcommand{\R}{\mathbb R}\newcommand{\B}{\mathcal B}\newcommand{\co}{\operatorname{conv}}
\newcommand{\osc}{\operatorname{osc}}\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\head}[1]{\par\smallskip\noindent{\color{teal}\bfseries #1.}\enspace}
\begin{document}
\noindent{\color{teal}\sffamily\bfseries MINIMAX APPROXIMATION}\par\bigskip
\noindent{\LARGE\bfseries\color{ink}Two radii for a perturbed finite maximum}\par\medskip
\noindent{\large Atsuo Sadahiro}\par\bigskip
\noindent\textbf{Abstract.}
We study a finite maximum of smooth functions near a separated interior minimum. Each error has Lipschitz constant at most $L$, and each pairwise error difference has constant at most $2q$. With independent offsets and nondegenerate active gradients, the least centered inradius of a balancing simplex gives the threshold for robust uniqueness. A strict secant test decides equality. The exact two-point modulus of the minimizer in the stable regime is $1/(\omega-q)$, where $\omega$ is the least half-width. We then restrict the errors to constrained offsets and a common spatial correction. For offsets that translate the linear model, we successively rescale the entire set of attainable positions. If the first spread occurs at order $r$, a correction of amplitude $O(t^{r+1})$ suffices to select any nonempty compact subset. Under the corresponding smoothness assumptions we compute the leading cost of selecting the whole set and the next coefficient after cancellation.

\smallskip
\noindent{\small\textbf{MSC 2020}\quad 90C31 (primary), 90C47 (secondary).}

\section{The question}
Fitting ten outputs with nine parameters by minimizing the largest absolute residual gives a maximum of twenty smooth branches. Only some branches tie at the solution. A small independent offset can change which ones tie. A small error that varies with the parameters can also change their slopes. How much slope can be tolerated? How accurately must one know the errors to locate the minimizer?

For example, let $F(x)=\max(x,-2x)$ on the line. For $L<1$ the perturbed branches are strictly increasing and strictly decreasing. Their intersection shifts by at most $2\delta/(3-2L)$ when each error changes by at most $\delta$. At $L=1$ the first branch can be flattened on a short interval to the right of zero. Thus uniqueness can fail although the limiting sensitivity from below is only two.

\head{Context}
Strong uniqueness and its role in approximation are surveyed in [1]. Weak sharp minima extend growth bounds to solution sets [2]. We ask for uniform uniqueness under separate errors and measure sensitivity between two perturbed problems. The scalar extension construction of [3] enters Section 6. The motivating contact equations come from [4]. Exact moduli for finite systems under canonical perturbations appear in [5]. Section 10 separates that setting from spatially varying errors. The following guide separates the error models used in the paper.
\newpage
\section*{Guide to the results}
The objective is a maximum of finitely many functions, called branches. Three questions organize the paper. When is the minimizer unique? If it is not unique, which points can minimize together? When offsets translate the first-order model, how much additional error selects the entire set of possible positions?

\head{I. Uniqueness and sensitivity (Sections 2--10)}
Each branch may receive its own constant offset. Theorem \ref{main} distinguishes the slope of each error from the slope of the difference between two errors. The first controls loss of uniqueness, the second the displacement modulus. Section 6 treats prescribed points at finite amplitude. Sections 7--8 apply the radii to a nine-variable local problem. Sections 9--10 give examples and a comparison with constant perturbations.

\head{II. Geometry of the minimizer set (Sections 11--15)}
Theorem \ref{dim} gives the largest attainable dimension without the nondegeneracy assumption. For constrained offsets the error model changes: only a common spatial error is allowed in addition to the offsets. Theorem \ref{selection} characterizes compact targets. Proposition \ref{aff} gives a finite test in the affine case.

\head{III. Translation offsets (Sections 16--27)}
Here the active gradient hull surrounds zero. Let $M_t$ be the maximum after the prescribed offsets and before adding the common error $h$. The set $Z_t$ consists of positions that can be selected. Its points need not all minimize $M_t$. The amplitude $A_t$ is the infimum of $\|h\|_\infty$ required to select all of $Z_t$, subject to the slope budget in Section 18.

\begin{center}
\begin{tabular}{ll}
Question & Result\\\hline
Where does the first spread appear? & Theorems \ref{zoom} and \ref{higher}\\
What does it cost to select a target? & Proposition \ref{exacttarget}\\
What is the coefficient at order $r+1$? & Proposition \ref{price}\\
Can every finite test miss a spread? & Section 23\\
What if the first cost coefficient vanishes? & Theorem \ref{next}
\end{tabular}
\end{center}

\head{A route through the examples}
Section 15 shows why a linear model can miss a segment. Section 19 realizes quadratic spread and cubic cost. Section 24 exhibits fourth-order spread after a branch drops out. Section 27 separates two mechanisms for a nonzero next coefficient: motion of the set and a tie at its boundary.

\newpage
\section{Two geometric scales}
Let $D$ be closed in a real normed space $E$ of dimension $n\ge1$. Let $F=\max_{1\le i\le m} f_i$ with continuous real branches on $D$, of class $C^1$ near an interior minimizer $o$. Normalize $F(o)=0$. Assume $\inf_{D\setminus B(o,r)}F>0$ for every sufficiently small $r>0$. Write $J=\{i:f_i(o)=0\}$ and $a_i=Df_i(o)$.
A set of indices in $J$ is balanced if its gradient hull contains zero. Assume
\[
 \tag{N}\text{no nonempty set of at most $n$ active indices is balanced.}
\]
A basis $B$ is a set of $n+1$ indices whose gradient simplex contains zero in its interior. Write $\B$ for all bases. Separation excludes an unbalanced $J$ by descent. A minimal representation of zero uses affinely independent points, so (N) gives a basis in every balanced set.

For a unit vector $v$, put $h_B(v)=\max_{i\in B}a_i v$. Define
\[
 \gamma=\min_{B,v}h_B(v),\qquad
 \omega=\min_{B,v}\frac{h_B(v)+h_B(-v)}2 ,
 \qquad 0<\gamma\le\omega .
\]
The first is the minimum, over basis simplices, of their centered inradii in the dual norm. The second is the least half-width. All minima here run over bases and unit vectors.

\head{Two bounds on the errors}
Set $F_e=\max_i(f_i+e_i)$ and $\|e\|_\infty=\sup_{x,i}|e_i(x)|$. For $0\le q\le L$ impose
\[
 \tag{E}\max_i\Lip(e_i)\le L,\qquad
 \max_{i,j}\Lip(e_i-e_j)\le 2q.
\]
Call $(L,q)$ stable if all sufficiently small errors in (E) give exactly one global minimizer $s(e)$. For stable parameters define
\[
 K(L,q)=\lim_{\epsilon\downarrow0}\ \sup_{e\ne e'}
 \frac{\|s(e)-s(e')\|}{\|e-e'\|_\infty},
\]
over pairs in (E) of amplitude at most $\epsilon$. Set $K(L)=K(L,L)$. When $q=0$ each error is a common function plus its own constant.
\begin{thm}\label{main}
Under (N), for every admissible $q$, every $L<\gamma$ is stable and every $L>\gamma$ is unstable. At equality stability holds exactly when some neighborhood of $o$ satisfies, for every $B\in\B$ and every ordered pair $z\ne y$ in it,
\[
 \tag{S}\max_{i\in B}(f_i(y)-f_i(z))>\gamma\|y-z\|.
\]
For every stable pair $(L,q)$,
\[
 \boxed{K(L,q)=(\omega-q)^{-1}},\qquad 1/0=+\infty .
\]
\end{thm}
\newpage
\section{Which branches can tie at a minimum?}
Use $a_i(x)=Df_i(x)$ in a small ball. Balance decisions persist there. Indeed each unbalanced hull stays away from zero and each balanced set contains a basis with strictly positive barycentric weights. Condition (N) persists as well. Let $\gamma_B(x)$ denote the centered inradius and $\gamma(x)$ the minimum over bases.
\begin{lem}\label{hull}
At each such $x$, the minimum dual distance from zero to any nonempty unbalanced hull equals $\gamma(x)$.
\end{lem}
\begin{proof}
A nearest boundary point of a minimizing basis lies on an unbalanced facet. This gives one inequality. Conversely let $p$ be nearest to zero in a minimizing unbalanced hull. Choose a minimal representation of $p$ on $k$ vertices. These are affinely independent, with $p$ in their relative interior. Suppress $x$.

Quotient the dual space by the span of the differences of these vertices. All project to $[p]$. Since a basis surrounds zero, the cone of all gradients fills the dual space. Write $-[p]=\sum c_i[a_i]$ with $c_i\ge0$ using at most $n-k+1$ terms, by eliminating linear dependencies. Put $c=\sum c_i$. For small $t>0$,
\[
 q_t=\frac{(1-t(1+c))p-t\sum c_i a_i}{1-tc}
\]
projects to $[p]$ and tends to $p$, so belongs to the original simplex. The enlarged hull contains $(1-t(1+c))p$. It must be balanced by minimality. It has at most $n+1$ vertices and thus is a basis by (N). The original vertices form a proper face, so $\|p\|_*\ge\gamma(x)$.
\end{proof}

\head{Localization and selection}
A sufficiently small amplitude localizes all minima to any prescribed small ball, since $|F_e-F|\le\|e\|_\infty$. Compactness of its closure gives existence. Indices outside $J$ are inactive there after shrinking the ball and amplitude. At a minimum $z$, the original gradients of the perturbed active branches have hull distance at most $L$. Otherwise a unit direction decreases all these branches faster than $L$, contradicting minimality. Thus if $\gamma(z)>L$ some basis is active.

For $L<\gamma$, derivative continuity on a small convex ball gives (S) with $L$ replacing $\gamma$. A basis active at $z$ then forces $F_e(y)>F_e(z)$ at every other nearby point. This proves subcritical stability.
\newpage
\section{The critical slope}
\head{Sufficiency of (S)}
Dividing the secant inequality by the distance and taking directional limits at any nearby $x$ gives $\gamma(x)\ge\gamma$. For an admissible error at $L=\gamma$ replace $e$ by $(1-1/k)e$, $k\ge2$. These errors have slope strictly below $\gamma$. The localization radius is fixed independently of $k$: at each localized minimizer $z_k$, $\gamma(z_k)\ge\gamma>(1-1/k)\gamma$, so Section 3 gives an active basis. Uniform convergence and localization give a convergent subsequence with a fixed basis, whose limit minimizes $F_e$ with that basis still active. Condition (S) forces strict increase from the limit to every other point of the localization ball, even after the errors are added.

\begin{lem}[A common perturbation]\label{dent}
Suppose $M$ is continuous on the closed domain of Section 2, $M\ge0$ with unique zero $z$. If $y\ne z$ and $M(y)\le L\|y-z\|$, $L>0$, a common perturbation of slope at most $L$ and amplitude at most $M(y)$ creates a second minimizer while retaining $z$.
\end{lem}
\begin{proof}
Take $h=\min_x(M(x)+L\|x-y\|)$. The minimum exists by coercivity. We have $0<h\le M(y)\le L\|z-y\|$. There is a minimizer $x_*\ne z$ of this auxiliary problem. Indeed, if $z$ attains $h$, then $y$ does as well. Subtract $(h-L\|x-y\|)_+$ from $M$. The definition of $h$ ensures nonnegativity, and the result vanishes at $z$ and $x_*$.
\end{proof}

\head{Necessity}
For any $L>0$, suppose there are ordered pairs $z,y$ tending to $o$, with $z\ne y$, and a basis $B$ on which
\[
 d=\max_{i\in B}(f_i(y)-f_i(z))\le L\|y-z\|.
\]
Use offsets $-f_i(z)$ on $B$ and $-\eta$ outside $B$. The resulting maximum $M$ has a unique minimum zero at $z$. Indeed the basis gives growth at least $(\gamma/2)\|x-z\|$ in a fixed ball by continuity of derivatives, and the original gap persists outside. Choose $\eta\to0$ large enough that the other branches are negative at both points, for example twice the maximum of $\|z-o\|+\|y-o\|$ and all positive values of the other branches there. Hence $M(y)=d$. Apply Lemma \ref{dent} to all branches. The pairwise error differences are constant and all amplitudes tend to zero.

\newpage
\head{Consequences for the threshold}
The preceding construction proves the necessity of (S) at equality. For $L>\gamma$ take $z=o$ and $y=o+tv$ along a minimizing basis direction in Section 2. The secant divided by $t$ tends to $\gamma$, hence is less than $L$ for small $t>0$. The same construction proves instability. In particular, $\gamma(x)<\gamma$ arbitrarily close to $o$ rules out stability at $L=\gamma$ by the derivative test at the start of Section 4.

\head{When all branches must receive the same error}
If even independent constants are prohibited and $e_i=h$ for all $i$, write
\[
 \Gamma=\min_{\|v\|=1}\max_{i\in J}a_i v.
\]
Then the critical slope is $\Gamma$, with stability at equality precisely if $F(y)-F(o)>\Gamma\|y-o\|$ for every sufficiently close $y\ne o$. Indeed, this radial condition at the allowed slope keeps $o$ the unique minimizer by direct comparison and localization. Its failure gives arbitrarily small common perturbations by Lemma \ref{dent}. The first-order expansion of $F$ at $o$ proves the strict subcritical and supercritical alternatives. In every stable case the minimizer is fixed, giving modulus zero. This class excludes unequal constant shifts allowed by (E) at $q=0$.

\section{Exact sensitivity}
\head{Upper bound}
Fix a stable pair with $q<\omega$. Every sufficiently small perturbation has an active basis at its minimizer by Sections 3 and 4. Let $\delta=\|e'-e\|_\infty$ and $x_t=s((1-t)e+te')$ on $[0,1]$. Localization, compactness and uniqueness make $x_t$ continuous. Given $\eta>0$, shrink the localization ball until all derivatives differ from their values at $o$ by at most $\eta$ in dual norm.

For $u$ sufficiently close to $t$, any basis active at $x_u$ for the interpolated errors at $u$ is also active at $x_t$ for those at $t$, since inactive indices have a strict gap at $t$. Write $v=x_u-x_t$ and let $\osc_B$ denote maximum minus minimum. Subtract the two equal-value systems on that common basis. The error class is convex. For the field at $u$, the oscillation over $B$ of its change from $x_t$ to $x_u$ is at most $2q\|v\|$ by (E). At fixed $x_t$ the interpolation contributes at most $2\delta|u-t|$ to the oscillation. Linearizing the original branches costs at most $2\eta\|v\|$. Hence
\[
 2\omega\|v\|\le\osc_B(a_i v)
 \le 2(q+\eta)\|v\|+2\delta|u-t|.
\]
\newpage
For $\eta<\omega-q$ this bounds the local slope of $x_t$ by $C=\delta/(\omega-q-\eta)$. To pass from this local estimate to the endpoints, use closedness. Indeed the set of times satisfying $\|x_t-x_0\|\le Ct$ is closed, contains zero and extends to the right of each of its points below one. Its maximum must be one. Repeating on any subinterval gives the full Lipschitz bound. Sending the amplitude and then $\eta$ to zero proves $K(L,q)\le1/(\omega-q)$.

\head{Sharpness by clipping the directional derivatives}
Choose a minimizing basis and unit vector $v$ for $\omega$. Write $b_i=a_i v$, $c=(\max_B b_i+\min_B b_i)/2$. Fix $0\le l\le q$ with $l<\gamma$ and put
\[
 p_i=\max(-l,\min(l,c-b_i)).
\]
For $q=0$ take $l=0$. Choose a norm-one functional $\phi$ with $\phi(v)=1$. On $B$ use errors
\[
 e_i(x)=p_i\max(0,\min(t,\phi(x-o))),\qquad
 e'_i(x)=e_i(x)+tc-f_i(o+tv)-tp_i .
\]
For the remaining branches set both errors to $-\sqrt{t}$. All slopes are at most $l$ and pairwise slopes at most $2l$, including comparisons with branches outside $B$. At $o$ the first system ties on $B$ at zero. At $o+tv$ the second ties there at $tc$. The other branches lie strictly below these levels for small $t>0$. On a fixed small ball, branch increments on $B$ dominate slope $l$ by Section 3. The gap outside the ball persists, so these are exactly the two minimizers. The amplitude tends to zero, and
\[
 \|e-e'\|_\infty=t\max_{i\in B}|c-b_i-p_i|+o(t)
 =t(\omega-l)+o(t).
\]
Take $l=q$ if $q<\gamma$. For $q=\gamma$ at a stable endpoint let $l\uparrow\gamma$ after taking the small-amplitude limit. This proves the lower bound, including infinity, and completes Theorem \ref{main}.

\head{Consequence}
For $q=L$, when $\omega>\gamma$, the optimal modulus stays bounded as $L$ increases to $\gamma$ from below. Thus an estimate of sensitivity in the unique regime need not warn of a loss of uniqueness. Conversely, $\omega=\gamma$ forces blow-up. At a stable endpoint the latter gives a single-valued minimizer without a finite local Lipschitz modulus.
\newpage
\section{A finite-amplitude test on a metric space}
The local theorem quantifies over arbitrarily small errors. A separate formula gives the least amplitude that forces specified points to minimize. Let $(D,d)$ now be a compact metric space, $f_i$ continuous, $S\subset D$ nonempty and compact. Write $H=\max_{s\in S}F(s)$. At $x\in D$ define
\[
 I_L(x)=\{i:f_i(x)+Ld(x,s)\ge f_i(s)\ \text{for every }s\in S\}.
\]
\begin{prop}
The least uniform amplitude of independent $L$-Lipschitz errors for which every point of $S$ is a global minimizer is
\[
 A_L(S)=\tfrac12\left(H-\inf_{x\in D}\max_{i\in I_L(x)}f_i(x)\right),
\]
with empty maximum equal to $-\infty$. Every finite value is attained.
\end{prop}
\begin{proof}
Suppose the common minimum is $h$ and the amplitude is at most $a$. Then $h\ge H-a$. At any $x$, a maximizing branch $i$ satisfies $f_i(x)+e_i(x)\ge h\ge f_i(s)+e_i(s)$ for all $s\in S$. Hence $i\in I_L(x)$ and $f_i(x)\ge H-2a$.

Conversely let the displayed value be finite and take $a=A_L(S)$, nonnegative by testing any $x\in S$. Set $h=H-a$ and use the capped cone envelopes
\[
 e_i(x)=\min\left(a,\ \inf_{s\in S}\{h-f_i(s)+Ld(x,s)\}\right).
\]
They are $L$-Lipschitz and bounded below by $-a$. At each point of $S$ all perturbed values are at most $h$. At every $x$ an eligible index has $f_i(x)\ge H-2a$ and every cone for that index has height at least $h-f_i(x)$. The cap has this property too. Thus $F_e(x)\ge h$ everywhere.
\end{proof}
Taking the infimum over distinct pairs gives the infimal amplitude of nonuniqueness. The pair infimum can fail to be attained. For $F=\max(x,-x)$ on $[-1,1]$, the pair $\{-t,t\}$ with $0<t\le1$ has infinite cost below slope one, since neither branch qualifies at zero. At slope one both qualify everywhere and the cost is $t/2$. The zero-error minimizer is unique.
\newpage
\section{A nine-variable contact problem}
\head{Data and scope}
Consider graph II of the crossing in [4]. Write $f(\tau,\tau^2 z)=\sum c_{km}\tau^k z^m$ using the tangent coordinates of that paper. Put $u=(u_2,\ldots,u_{10})$, $z(\tau)=\sum u_j\tau^{j-2}$, and
\[
 F_k(u)=[\tau^k]f(\tau,\tau^2 z(\tau)),\qquad
 H(u)=\max_{11\le k\le20}|F_k(u)|.
\]
This cost measures the largest coefficient needed to cancel orders 11 through 20 by a common height translation. We study a local minimum, conditional on the supplied graph enclosures. Use $\|x\|_a=\max_j |x_j|/a_j$ with
\[
 a=(0.000015,\ 0.00025,\ 0.0014,\ 0.0023,\ 0.059,\ 0.071,\ 3.7,\ 4,\ 22).
\]
Fix $s=(+,+,-,-,+,+,+,-,+,+)$ and solve $s_kF_k(u)+r=0$ for all ten indices. At the certified root $u_2$ is less than the second coefficient of the seam, so this graph is selected on both sides. The positive value $r_*$ lies between $60051.42139923739570$ and $60051.42139923739571$. Exactly the branches $-s_k F_k$ tie.

\head{Two formulas from one inverse}
Set $A=D(s_kF_k)_k$ at the root and write $[A,{\bf1}]^{-1}$ with first nine rows $U$ and last row $w^T$. All $w_k>0$. Thus the active gradients $-A$ form a basis, and the root is the unique minimizer on any sufficiently small closed ball about it by the positive linear growth bound. Theorem \ref{main} applies on such a ball. The barycentric coordinates of a covector $\xi$ relative to the rows of $-A$ are $w^T-\xi U$, since $UA=I$, $U{\bf1}=0$ and $w^TA=0$. Their nonnegativity on a centered dual ball gives the first formula below.
\[
 \gamma^{-1}=\max_{j,k}\frac{|U_{jk}|}{a_jw_k},
 \qquad
 \omega^{-1}=\max_j\frac{\sum_k|U_{jk}|}{a_j}.
\]
Indeed, the least uniform norm of $Av+c{\bf1}$ over constants $c$ is half the spread of $Av$. Conversely any vector $b$ has the representation $AUb+{\bf1}w^Tb=b$. Therefore the reciprocal half-width equals the operator norm of $U$ from the uniform norm to $\|\cdot\|_a$, giving the second formula.

\newpage
\section{Numerical certificate and interpretation}
\head{A local conclusion}
All endpoints below are outward decimal bounds. The independent error model acts on the individual branches. It need not arise from perturbing one underlying analytic function.
\begin{center}
\begin{tabular}{lrr}
Quantity & Lower bound & Upper bound\\\hline
$\gamma$ &1.01381974236823&1.01381974236824\\
$\omega$ &13.07552648413326&13.07552648413327\\
$K(0)$ &0.07647875603429&0.07647875603430\\
$K(1,1)$ &0.08281212428410&0.08281212428411\\
$\lim_{L\uparrow\gamma}K(L)$ &0.08290700656295&0.08290700656296
\end{tabular}
\end{center}
The unique maximizing entry in the first formula has input degree 6 and output degree 18. Differentiating the reciprocal radius in $u_2$ gives a value between $-0.246$ and $-0.245$. Thus at nearby points with slightly smaller $u_2$ the local radius is smaller. The derivative test of Section 4 gives instability at equality. The least sensitivity bound remains finite from below.

\head{Verification}
Use the final ten numbers of \texttt{incumbent.txt} as a rational center $z_0$ for $(u,r)$. Write $G=(s_k F_k+r)_k$. Evaluate $G$ and its Jacobian by truncated Horner multiplication, differentiating in $z$ and shifting by $j-2$ powers for $u_j$. Let $J$ enclose the Jacobian on the uniform box of radius $10^{-31}$. An approximate inverse $R$ formed by rational elimination at the center satisfies
\[
 \eta=\|I-RJ\|_\infty<10^{-21},\qquad
 \|RG(z_0)\|_\infty<10^{-60}
\]
with interval upper bounds. Hence $z\mapsto z-RG(z)$ contracts the box into itself and $R$ is nonsingular. Each inverse column differs from $R_k$ by at most $\eta\|R_k\|_\infty/(1-\eta)$. Substitution gives the table. For the derivative use $-(DG)^{-1}(\partial_{u_2}DG)(DG)^{-1}$ and the unique maximizing entry.

\head{Reproduction}
Run \texttt{python3 check.py} with assertions enabled. It checks these bounds and the planar example by rational arithmetic. All 121 supplied graph II intervals from [4] lie inside the corresponding working intervals. The optional \texttt{fresh.py} rebuilds the Taylor enclosures with python-flint. These tests do not establish global minimality.
\newpage
\section{Examples and limits}
\head{Four observations in the Euclidean plane}
Use linear branches with gradients $A=(1,0)$, $B=(0,1)$, $C=(-1,-1)$ and $D=(-2,-1)$. The only balanced triples are $ABC$ and $ABD$. Their positive weights are $(1,1,1)/3$ and $(2,1,1)/4$. For a triangle the centered radius is its least distance to a supporting edge line, and the minimum width is the least altitude. Indeed, between successive changes of the two supporting vertices the directional width is a positive sinusoid with negative second derivative, so a minimum occurs at an edge normal.
\begin{center}
\begin{tabular}{lccc}
Basis & Centered radius & Half-width & Longest edge\\ \hline
$ABC$ & $1/\sqrt5$ & $3/(2\sqrt5)$ & $\sqrt5$\\
$ABD$ & $1/\sqrt{10}$ & $2/\sqrt{10}$ & $\sqrt{10}$
\end{tabular}
\end{center}
The full hull has centered radius $1/\sqrt5$ by its edges $AB,BD,DC,CA$. With independent offsets even $q=0$ gives threshold $1/\sqrt{10}$, whereas identical errors give $1/\sqrt5$. For $q=L$ uniqueness holds at slopes below $1/\sqrt{10}$. Equality is unstable by linearity. For $q=L$ the limiting modulus from below is $\sqrt{10}$. At slope zero it is $\sqrt{10}/2$.

At $L=2/5$, lower branch $C$ by $t>0$ and subtract $\min(t,\|x\|/\sqrt{10})$ from every branch. The maximum stays nonnegative by the radius of $ABD$. It vanishes at $x=s(1,-3)$ for $0\le s\le t$ since $2s-t\le s$. Identical errors at this slope always preserve the unique minimum.

\head{A stable endpoint with infinite modulus}
On $[-1,1]$ take branches $\pm(x+x^3)$. Then $\gamma=\omega=1$ and (S) holds since the cubic is strictly increasing. With branch errors $\mp x$ clipped to $[-t,t]$, the maximum near zero becomes $|x^3|$. Adding opposite constants $-t^3,t^3$ moves the unique minimizer from zero to $t$. The ratio is $t^{-2}$. At the same $L=1$ with $q=0$ the modulus is one. The linear example in Section 6 has the same gradients and a different endpoint.

\head{Scope}
Theorem \ref{main} assumes (N), the full class (E) and an interior minimum. Constraints coupling the errors, a boundary minimum, or a parameter-dependent active family require separate analysis. Converting these statements to a global assertion about the ten-coefficient problem would require identifying and localizing all its global minimizers.

\newpage
\section{Comparison with canonical perturbations}
For affine branches and independent constant offsets $b_i$, the epigraph formulation reads
\[
 \min_{x,t}\ t\quad\text{subject to}\quad
 a_i x+f_i(o)+b_i\le t,
\]
in coordinates centered at $o$. The local solution for each active basis is obtained from a square inverse. The upper block gives the displacement in $x$, while the last row describes the change of optimal value. These two outputs need not have the same modulus.

C\'anovas, Hantoute, L\'opez and Parra [5, Theorem 4.1 and Corollary 4.2] study canonical perturbations of convex programs. Their finite linear result gives an exact modulus for the optimal set mapping in that setting. We regard the constant-offset calculation as a point of comparison. Theorem \ref{main} measures the position coordinate and allows branch errors that depend on the decision variable. Even an affine branch can become nonconvex. The sup norm measures the distance between two error fields, while the two slope bounds constrain each field separately.

\head{Separating the two bounds}
For the example of Section 7 the formula implies
\[
 K(L,0)=1/\omega,\qquad
 \frac{K(L,q)}{K(L,0)}=\frac{1}{1-q/\omega}
 \quad(0\le q\le L<\gamma).
\]
For instance $L=1$ allows a common error that varies with position, yet the modulus remains $1/\omega$ when $q=0$. At $q=1$ the modulus increases to $1/(\omega-1)$. In both classes the endpoint $L=\gamma$ is unstable. The common perturbation in Lemma \ref{dent} explains why the uniqueness threshold is unchanged. Restricting the relative slopes changes the extremal displacement in Section 5.

\newpage
\section{How large can the minimizer set become?}
Drop (N), retaining the other assumptions of Section 2. Write $k$ for the smallest cardinality of a balanced subset of $J$ and put $d=n-k+1$. Thus $1\le k\le n+1$, and (N) means $d=0$. We use Hausdorff dimension in the given norm.

\begin{thm}\label{dim}
For all sufficiently small $L\ge0$ and sufficiently small amplitudes, the minimizers lie in a finite union of Lipschitz graphs of dimension at most $d$. Conversely, for every $L>0$ and every amplitude budget $\epsilon>0$, errors of the form $e_i=h+b_i$ with constant $b_i$, $\Lip(h)\le L$ and $\|e\|_\infty<\epsilon$ can make the minimizer set exactly a closed embedded $C^1$ disk of dimension $d$ containing $o$.
\end{thm}

In particular, the maximum attainable Hausdorff dimension at small positive slopes is $d$, even for $q=0$. A positive interval of robust uniqueness exists exactly under (N), by Theorem \ref{main} and the disk construction. A zero-dimensional disk means a singleton.

\head{Proof of the upper bound}
Choose $L$ below half the least distance of the origin from any nonempty unbalanced gradient hull at $o$, omitting this bound if none exists. In a small ball such hulls remain at distance greater than $L$. Localization and the descent argument of Section 3 imply that the active indices at each perturbed minimum contain a subset $B$ minimal for balance \emph{at $o$}. These finitely many candidate subsets do not depend on the errors.

For $i_0\in B$, write $T_B=(f_i-f_{i_0})_{i\in B\setminus\{i_0\}}$. Minimality implies affine independence, so $P=DT_B(o)$ is onto. Split $E=\ker P\oplus V$ and use the maximum norm on the target. For two minima $x,y$ with this tie, write $x-y=u+v$ in the splitting. Then
\[
 c_B\|v\|\le\|P(x-y)\|_\infty
 \le(\eta+2q)(\|u\|+\|v\|),
\]
where $c_B>0$ bounds $P$ below on $V$ and $\eta$ bounds the derivative variation. Choose the ball and $L$ so that $\eta+2L<c_B/2$ for all nonsingleton candidates. Then $\|v\|\le\|u\|$, giving a graph over a subset of $\ker P$ of dimension at most $n-|B|+1\le d$. For singletons use the whole space. Lipschitz maps cannot increase Hausdorff dimension, as follows by mapping covers.

\newpage
\head{Proof of attainment}
Fix a balanced $B$ of size $k$ with positive weights $\lambda_i$ summing to one and $\sum_B\lambda_i a_i=0$. By the implicit function theorem the tie locus $T_B=0$ near $o$ is a $C^1$ manifold of dimension $d$ (the entire neighborhood for $k=1$). Write
\[
 g=\sum_{i\in B}\lambda_i f_i,\qquad Dg(o)=0.
\]
Choose a convex open ball $U$ about $o$ on which $\Lip(g)\le L/2$. Let $\rho>0$ be a lower bound for $F$ outside $U$. Take $0<t<\min(\rho/2,\epsilon/4)$ and lower all branches outside $B$ by $t$, leaving those in $B$ fixed. Denote this maximum by $M$. We have $M\ge F-t\ge-t$ everywhere and $M\ge g$ in $U$.

At $o$ all outside branches are now strictly below the tie. Choose a compact coordinate disk $S$ centered in the chart at $o$ on the tie locus inside $U$, small enough that $M=g$ on $S$ and $|g|<t$ there. For $d>0$ take positive chart radius. Add the same function to every branch:
\[
 h(x)=\min\left(2t,\ \min_{s\in S}\{-g(s)+L\|x-s\|\}\right).
\]
This function has slope at most $L$ and lies in $[-t,2t]$. At each $s\in S$ it equals $-g(s)$ by the Lipschitz bound for $g$. For $x\in U$ every cone gives
\[
 M(x)-g(s)+L\|x-s\|\ge (L/2)\|x-s\|.
\]
The cap gives $M(x)+2t\ge t$. Thus $M+h$ is positive in $U\setminus S$. Outside $U$ we have $M+h\ge\rho-2t>0$. This proves exact attainment. The chart can be chosen as a graph over a Euclidean disk, hence is bi-Lipschitz on a sufficiently small closed disk and gives dimension $d$.\hfill$\square$

\head{An explicit segment}
In the Euclidean plane let $f_\pm(x,y)=\pm x+y^2$ and add branches $\pm y$. The origin has linear growth, but $k=2$. For small $t>0$ lower $\pm y$ by $2t$ and add $-\min(y^2,t^2)$ to all four branches. The slope is at most $2t$. The first pair forces $x=0$, $|y|\le t$ at level zero, and the lowered pair is strictly negative there. This realizes exactly the segment predicted by the theorem.

\newpage
\section{The exceptional case of constant offsets}
At $L=0$ each error is constant. A local test works without (N). Fix a sufficiently small open ball $U$ about $o$ where indices outside $J$ have a uniform gap below the maximum. For distinct $y,z\in U$ put
\[
 m_i=\max(f_i(y),f_i(z)),\qquad
 P_{y,z}(x)=\max_{i\in J}(f_i(x)-m_i).
\]
\begin{prop}
Constant-offset stability fails exactly when there are distinct pairs $y,z$ arbitrarily close to $o$ with $P_{y,z}\ge0$ throughout $U$.
\end{prop}
\begin{proof}
If both points minimize at height $a$ with small offsets $b_i$, then $b_i\le a-m_i$. Only $J$ can attain the perturbed maximum in $U$, proving the inequality. Localization supplies arbitrarily close pairs in the unstable case.

Conversely set $b_i=-m_i$ on $J$ and zero elsewhere. These offsets tend to zero as the pair approaches $o$. The maximum in $U$ equals $P_{y,z}$ for sufficiently close pairs. It is nonpositive at both points by construction, hence zero there under the stated test. Outside $U$ positivity persists by the original gap.
\end{proof}

\head{Identical first derivatives, different conclusions}
On $[-1/2,1/2]$ consider $f_1=x^2$ and a second branch $f_2$ from the table. Both values and derivatives vanish at zero in every case. Subtract the first offset and denote the remaining offset by $b$.
\begin{center}
\begin{tabular}{lll}
$f_2$ & Minimizers for small $b>0$ & Stability at $L=0$\\\hline
$0$ & $[-\sqrt b,\sqrt b]$ & fails\\
$x^2/2$ & $\{0\}$ & holds, $K(0)=0$\\
$-x^3$ & $\{r\}$, $r^2+r^3=b$ & holds, $K(0)=+\infty$
\end{tabular}
\end{center}
For $b\le0$ all three have unique minimum at zero. In the last row for $b>0$ the decreasing branch crosses the increasing right half of the parabola at $r>0$. Negative points cost at least $b$. For two offsets the displacement satisfies
\[
 |r-r'|^2\le |b-b'|\le 2\|e-e'\|_\infty,
\]
taking $r=0$ for $b\le0$. This follows by subtracting the two root equations for positive offsets. Comparing zero errors with $(-b/2,b/2)$ gives $r/\sqrt{b/2}\to\sqrt2$. Thus the optimal local H\"older exponent is $1/2$ with sharp constant $\sqrt2$.

\newpage
\section{Linear constraints on the offsets}
Retain Section 2 without (N). Fix a linear subspace $W\subset\R^m$. We now allow only errors $e_i=b_i+h$, where $b\in W$ and $h$ is a common scalar function. Measure smallness by $\|b\|_\infty+\|h\|_\infty$. This is equivalent for local purposes to small total errors: subtract $e(o)$ componentwise from the field to isolate $h-h(o)$, then choose a bounded linear lift of $b$ modulo constants within $W$ and absorb the scalar remainder into $h$.

Write $M_b=\max_i(f_i+b_i)$, and let $I_b(x)$ be its full maximizing index set. In a small closed ball $U$ about $o$, only indices in $J$ can maximize for small $b$. Define
\[
 Z_b=\{x\in U:0\in\co\{a_i:i\in I_b(x)\}\}.
\]
The tie is measured at $x$ but the gradients are frozen at $o$. This set is compact: it is the finite union over balanced subsets of the closed sets on which their indices all attain the maximum.

\begin{thm}\label{selection}
For each sufficiently small fixed $L>0$ and each $\epsilon>0$, there is an arbitrarily small ball $U$ as above with the following properties.
\begin{enumerate}
\item For all sufficiently small $b,h$ with $\Lip(h)\le L$, every minimizer belongs to $Z_b$.
\item For all sufficiently small $b\in W$, $Z_b$ is nonempty and every nonempty compact $S\subset Z_b$ is exactly the minimizer set for some common $h$ with $\Lip(h)\le L$ and $\|b\|_\infty+\|h\|_\infty<\epsilon$.
\end{enumerate}
\end{thm}

Consequently, at this slope, robust uniqueness is equivalent to the existence of a fixed neighborhood in which $Z_b$ is a singleton for every sufficiently small admissible $b$. The supremum of attainable Hausdorff dimensions in the vanishing-amplitude limit is
\[
 \lim_{\delta\downarrow0}\ \sup_{b\in W,\ \|b\|_\infty<\delta}\dim_H (Z_b\cap B(o,\delta)) .
\]
Indeed the two inclusions of attainable sets hold with possibly different smallness bounds. Taking $S=Z_b$ gives the lower bound. Dimension zero alone does not distinguish a singleton from a finite collection.

\newpage
\head{Proof of Theorem \ref{selection}}
Choose $L$ below half the least positive distance of an unbalanced hull from zero, omitting the restriction if there are none. Shrink $U$ so every derivative varies from its value at $o$ by less than $L/2$ in dual norm. Localization and the descent argument of Section 3 prove the first assertion. In particular $h=0$ gives nonemptiness.

For $s\in Z_b$ choose convex weights on $I_b(s)$ balancing at $o$. The corresponding weighted average of $f_i+b_i$ agrees with $M_b$ at $s$, lies below it everywhere and has derivative norm at most $L/2$ in $U$. Thus, simultaneously for all such $s$,
\[
 M_b(x)\ge M_b(s)-(L/2)\|x-s\|\qquad(x\in U).
\]
Call the current ball $V$ and let $\rho_V>0$ bound $F$ below off $V$. Given $\epsilon$, choose $0<c<\min(\epsilon/3,\rho_V/2)$ and shrink $U$ inside $V$ until $|F|<c/4$ there. For a prescribed $S$ use
\[
 h(x)=\min\left(c,\min_{s\in S}\{-M_b(s)+L\|x-s\|\}\right).
\]
Take $\|b\|_\infty<c/4$. Then $-c/2\le h\le c$, and the desired amplitude bound holds. On $U$, every cone added to $M_b$ gives at least $(L/2)\|x-s\|$, with equality at its center. The cap gives at least $c-\|b\|_\infty$. Thus the zero set in $U$ is exactly $S$.

The cone argument holds throughout $V$, while off $V$ we have $M_b+h\ge\rho_V-\|b\|_\infty-c/2>0$. This proves the second assertion.\hfill$\square$

\head{Quantifiers}
For uniqueness, apply the construction with $\epsilon$ below a proposed stability budget. Conversely localization puts all minimizers in any fixed testing neighborhood for small errors. For the dimension formula, localization gives the upper bound for each fixed $\delta$. For the reverse bound use any sufficiently small $\delta$ with $\overline B(o,\delta)\subset U$ and $\delta$ below the offset budget, taking $S=Z_b$ in $U$. Shrinking the testing ball with the requested amplitude is essential: for a single branch $x^2$, every nearby point passes the frozen test.

\newpage
\section{A finite test for affine branches}
Suppose the active branches are affine near $o$, in coordinates $o=0$. For each nonempty $I\subset J$ retain it if it is balanced and the following linear system has a solution in $x,c,b$:
\[
 b\in W,\quad a_i x+b_i=c\ (i\in I),\qquad
 a_j x+b_j\le c-1\ (j\in J\setminus I).
\]
Call the resulting list $\mathcal A_W$ and put $r_I=\operatorname{rank}(a_i-a_{i_0})_{i\in I}$ for any $i_0\in I$. The list includes $J$.

\begin{prop}\label{aff}
The limiting dimension in Theorem \ref{selection} is
\[
 d_W=n-\min_{I\in\mathcal A_W}r_I.
\]
At small positive slopes robust uniqueness holds exactly when $d_W=0$. In that case the exact critical slope is
\[
 \alpha_W=\min_{I\in\mathcal A_W}\min_{\|v\|=1}\max_{i\in I}a_i v>0,
\]
and equality is unstable.
\end{prop}
\begin{proof}
Strict gaps can be scaled to at least one. Conversely scaling a feasible configuration toward zero realizes its exact tie locally with arbitrarily small offsets. For a fixed offset each exact tie is relatively open in the affine equality space of dimension $n-r_I$. Its nonempty local pieces at interior points thus attain that dimension. Finite union gives the formula.

Inside the ball, $Z_b$ consists of the minimizers of the convex maximum of the active affine extensions: balance gives a constant supporting average, and failure of balance gives descent. Two such points force their entire segment, proving the uniqueness test. When $d_W=0$, each retained hull contains zero in its interior. Otherwise a supporting direction makes all active increments nonpositive, creating a short minimizing segment at a realization. This proves positivity.

At the minimizer of $M_b$ the tied branches give radial growth at least $\alpha_W$ throughout the ball. Smaller common slopes keep this point unique by localization. For equality realize a minimizing tie near zero and move a short distance in a minimizing direction. Strict gaps ensure exact growth $\alpha_W$ along this segment. Lemma \ref{dent} applied to $M_b-\min M_b$ gives arbitrarily small common errors creating another minimum. Localization ensures the local affine minimum is global for small offsets.
\end{proof}

\newpage
\section{What the constraint changes}
\head{One allowed direction}
In the Euclidean plane take branches $x,-x,y,-y$. For $b=(-t,t,0,0)$ the maximum is $\max(|x-t|,|y|)$. Thus $d_W=0$ and $\alpha_W=1/\sqrt2$ for the line of these offsets. Admitting the additional direction $(0,0,-1,-1)$ permits $\max(|x|,|y|-s)$ for $s>0$. Its minimizers form the segment $x=0$, $|y|\le s$. The dimension is exactly one by Section 11. The number of independent offsets by itself is insufficient: the second direction alone already gives dimension one.

The enumeration has one balanced full tie for the zero space or translation alone. With the lowering direction alone or both directions it has seven: two opposite pairs, four triples at segment endpoints, and the full quartet. Both signs of the offset are allowed.

\head{A second-order obstruction}
Keep only the first offset line. Replace the last two branches by $y-x^2,-y-x^2$. All values and gradients at zero are unchanged. Now
\[
 M_b(x,y)=\max(|x-t|,|y|-x^2).
\]
Its minimum is zero exactly on $x=t$, $|y|\le t^2$. For every small nonzero $t$ this gives dimension one, again maximal by Section 11. Linearizing the branches before checking feasibility loses the entire segment.

\head{Two isolated minima before adding a common error}
Take $x,-x,y^2-x^2,x^2-y^2$ with the first offset line. Then
\[
 M_b(x,y)=\max(|x-t|,|y^2-x^2|).
\]
Its two zeros for $t\ne0$ are $(t,\pm t)$. The frozen gradients of the last two branches are zero, so $Z_b$ also includes points where either of these branches is maximal. Thus counting the zeros of $M_b$ alone need not predict the result for positive slopes.

Indeed along $x=t$ the last pair dominates, and strict domination holds in open neighborhoods whenever $y^2\ne t^2$. Such neighborhoods exist arbitrarily close to zero even for $t=0$. The limiting dimension is therefore two. Theorem \ref{selection} can realize a compact disk inside one of these open regions.

\head{Scope of the computation}
The affine test uses full maximizing sets. Merely finding a balanced subset of the active gradients would count the pair $x,-x$ in the translated square even though those branches cannot tie at a minimum without the other two. In the curved problem it is the actual inequalities between branch values that decide whether the pair can be exposed.

\newpage
\section{A second-order limit for translation offsets}
Use Euclidean coordinates with $o=0$ and assume $C^2$ branches near zero. Drop (N) but suppose the full active hull contains zero in its interior, so
\[
 \max_{i\in J}a_i u\ge\beta\|u\|\qquad(\beta>0).
\]
Fix $v$ and allow the offset line $b_i(t)=-t a_i v$ on $J$, zero elsewhere. Write $M_t=M_{b(t)}$ and $Z_t=Z_{b(t)}$ in a sufficiently small fixed closed ball. The linear model merely translates its unique minimum to $tv$. For any vector of heights $p$ indexed by $J$ define
\[
 P(p)=\operatorname{arg\,min}_w\max_{i\in J}(a_i w+p_i),\qquad
 Q_i=\tfrac12 D^2 f_i(0)[v,v].
\]
Here $\operatorname{arg\,min}$ denotes the full solution set. It is a compact nonempty polytope by the growth assumption. Hausdorff distance $d_H$ is the larger of the two directed maximum distances to the other set.

\begin{thm}\label{zoom}
For $t\to0$, $t\ne0$,
\[
 d_H\left(\frac{Z_t-tv}{t^2},P(Q)\right)\longrightarrow0.
\]
With locally Lipschitz Hessians the distance is $O(|t|)$. In particular
\[
 \operatorname{diam} Z_t=t^2\big(\operatorname{diam}P(Q)+o(1)\big).
\]
For any sufficiently small fixed slope budget, every nonempty compact subset of $Z_t$ is attainable as the exact minimizer set by a common error of amplitude $O(|t|^3)$ and slope $O(|t|)$, uniformly in the subset.
\end{thm}

The limit describes all positions available under a common error. The minimizers of $M_t$ alone may occupy only one end of this set. We first prove a uniform estimate for the auxiliary linear problem, then prove both directions of the convergence without any independence assumption on the tied gradients.

\head{Localization at quadratic scale}
Put $R_i(x)=f_i(x)-a_i x$ for $i\in J$. At $x\in Z_t$ take balancing weights on the maximizing indices. Their weighted average shows $M_t(x)=O(\|x\|^2)$, whereas $M_t(x)\ge\beta\|x-tv\|-C\|x\|^2$. Hence $\|x-tv\|\le C'\|x\|^2$. Shrinking the fixed ball gives $\|x\|\le2|t|\|v\|$ and then $\|x-tv\|=O(t^2)$. Nonemptiness follows from Section 13 or directly by descent at a minimum of $M_t$.

\newpage
\section{Recovering every point of the limit}
\head{Uniform control of polytope motion}
Let $m(p)$ denote the minimum defining $P(p)$. Its change under a height change is at most $\|p-p'\|_\infty$. The set $P(p)$ is given by $a_i w\le m(p)-p_i$. There is a constant $H$ depending only on the rows such that
\[
 d_H(P(p),P(p'))\le H\|p-p'\|_\infty.
\]
Indeed project $w\in P(p)$ onto $P(p')$ at $z$. If $u=w-z\ne0$, it is a nonnegative combination of the active outward normals. Otherwise separation from their closed finite cone gives a feasible small step from $z$ with positive inner product with $u$, contradicting projection. Elimination of linear dependencies gives independent rows in the combination. Their coefficients sum to at most $C\|u\|$ by taking the worst inverse bound over finitely many independent sets. Each such row satisfies $a_i u\le2\|p-p'\|_\infty$. Multiplication by the coefficients gives $\|u\|^2\le2C\|u\|\|p-p'\|_\infty$. Exchange the two sets to finish.

\head{An exact fixed point description}
For bounded $w$ put $p_{t,i}(w)=R_i(tv+t^2w)/t^2$. On each fixed ball in $w$,
\[
 \delta_t=\sup_w\|p_t(w)-Q\|_\infty=o(1),\qquad
 \Lip(p_t)=O(|t|).
\]
Taylor expansion gives the first estimate, with $O(|t|)$ for Lipschitz Hessians. The second follows by differentiating in $w$. On that ball for small $t$,
\[
 tv+t^2w\in Z_t\quad\Longleftrightarrow\quad w\in P(p_t(w)).
\]
Indeed the maximizing indices coincide after rescaling. Balance of those rows is exactly optimality for the affine maximum with heights held fixed.

Choose the ball to contain $P(Q)$ with margin one and all rescaled candidates by Section 16. The uniform bound gives the outer distance $H\delta_t$. Conversely start at any $w_0\in P(Q)$ and project $w_j$ onto $P(p_t(w_j))$ to get $w_{j+1}$. All target polytopes lie in the ball once $H\delta_t<1$. The first step has length at most $H\delta_t$. Each subsequent step is at most $H\Lip(p_t)<1/2$ times the preceding length because $w_j\in P(p_t(w_{j-1}))$. Thus all iterates stay in the ball for small $t$. Their limit is a fixed point by the uniform bound and lies within $2H\delta_t$ of $w_0$. This proves the two-sided claim. Diameters differ by at most twice Hausdorff distance.

\newpage
\section{The common error needed for selection}
\head{Exact targets on a metric space}
Let $M$ be continuous on a metric space $(D,d)$ with attained minimum $\mu$, and let $S$ be nonempty and compact. Put $\Delta=\max_S M-\mu$. Section 6 allowed independent errors and required inclusion. Here a single error must give equality of sets.

\begin{prop}\label{exacttarget}
For $L\ge0$ there exists a bounded $L$-Lipschitz $h$ with $\operatorname{arg\,min}(M+h)=S$ if and only if
\[
 M(s)-M(x)\le Ld(x,s)\quad(s\in S,\ x\in D),
 \qquad\text{strict for }x\notin S.
\]
When feasible, the amplitude infimum is $\Delta/2$. It is attained exactly when $S$ contains all minimizers of $M$.
\end{prop}
\begin{proof}
Comparing $s$ to $x$ proves necessity. Comparing a highest target to any original minimizer proves the amplitude bound. At equality both points must tie, so every original minimizer must belong to $S$.

For sufficiency put $a=\Delta/2+\eta$, $c=\mu+\Delta/2$ with $\eta>0$, and set
\[
 h(x)=\min\left(a,\min_{s\in S}\{c-M(s)+Ld(x,s)\}\right).
\]
This is $L$-Lipschitz and bounded below by $-\Delta/2$. Adding $M(x)$ to the inner minimum gives $c$ on $S$ and strictly more off $S$ by compactness. The cap gives at least $c+\eta$. Sending $\eta$ to zero proves the infimum. Taking $\eta=0$ works if all original minimizers lie in $S$, because the cap then gives strictly more than $c$ off $S$.
\end{proof}

\head{Uniform slope for translation offsets}
Apply the proposition to $M_t$ and any nonempty compact $S\subset Z_t$. A minimizer $z$ of $M_t$ belongs to $Z_t$ by localization and descent. By Section 16 all candidates lie in a ball of radius $A|t|$ about zero and have diameter $O(t^2)$. At any candidate $s$, use a weighted average of tied branches balancing at zero. Its derivative vanishes there and its Hessian is bounded. On the ball of radius $2A|t|$ this gives
\[
 M_t(x)\ge M_t(s)-C|t|\|x-s\|.
\]
Taking $x=z$ gives $\Delta=O(|t|^3)$. Outside the larger ball $\|x-s\|\ge A|t|$, so $M_t(x)\ge\min M_t$ gives the same estimate with a larger uniform $C$. Thus $L=K|t|$ with $K>C$ works for every target. Taking $\eta=|t|^3$ completes Theorem \ref{zoom}. For $S=Z_t$ the optimal amplitude is attained.
\newpage
\section{Sharpness and what second order misses}
\head{A quadratic segment with a cubic selection cost}
On $[-1/4,1/4]^2$ take
\[
 M_t(x,y)=\max(|x-t|,|y|-x^2)+xy,\qquad 0<t<1/8 .
\]
The four gradients at zero are the signed coordinate vectors. The translation uses $v=(1,0)$ and $Q=(0,0,-1,-1)$. Thus $P(Q)=\{0\}\times[-1,1]$. A balanced full tie must include an opposite pair. The last pair could tie only at $y=0$ where $-x^2$ cannot dominate $|x-t|$. Hence
\[
 Z_t=\{t\}\times[-t^2,t^2].
\]
On this segment $M_t=ty$. Every global minimum belongs to $Z_t$ for small $t$, so the unique minimum is $-t^3$ at the lower endpoint. The original problem at $t=0$ has its unique minimum at zero since $|x|+xy\ge3|x|/4$ and the restriction at $x=0$ is $|y|$.

Selecting the entire segment has infimal common amplitude $t^3$ by Section 18. The two endpoints force a slope of at least $t$, since their objective difference is $2t^3$ across distance $2t^2$. Thus the quadratic diameter, cubic amplitude and linear slope orders are all sharp. For example, the common correction $-ty$ makes the segment minimize: the corrected cost is bounded below by $|x-t|+(x-t)y\ge3|x-t|/4$. Clip $-ty$ to $[-t^3,t^3]$. For $y>t^2$ clipping increases the correction. For $y<-t^2$ the corrected value is $M_t+t^3>0$ by uniqueness of the original minimum. Thus both lower bounds are attained simultaneously.

\head{A nonzero rescaling error}
For $\max(|x-t|,|y|-x^2-xy)$ the last pair again cannot dominate at $y=0$. The segment at $x=t$ has endpoints $-t^2/(1+t)$ and $t^2/(1-t)$. Its rescaled Hausdorff distance to the limiting segment is $t/(1-t)$, showing the rate in Theorem \ref{zoom} is sharp.

\head{Identical quadratic data}
Replace the example by the two models
\[
 \max(|x-t|,|y|),\qquad \max(|x-t|,|y|-x^4).
\]
They agree through second order at the original point branch by branch. Both give $P(Q)=\{0\}$, but the first has just one candidate and the second has the entire segment $x=t$, $|y|\le t^4$. These are also their actual minimum sets. Replacing the fourth power by any higher even power delays the separation further. The second-order limit controls scale and shape at that scale. It cannot certify eventual uniqueness from a singleton limit.

\newpage
\section{Successive orders after a singleton limit}
Retain Section 16 and take $t\downarrow0$. For the opposite direction replace $v$ by $-v$. Assume $C^r$ regularity for the finite order $r\ge2$ under consideration. Write $g_i(x,t)=f_i(x)-t a_i v$ on $J$. Start with $c_1(t)=tv$ and $I_1=J$. At step $j=2,\ldots,r$ form
\[
 q_{j,i}=[t^j]g_i(c_{j-1}(t),t),\quad
 P_j=\operatorname{arg\,min}_w\max_{i\in I_{j-1}}(a_iw+q_{j,i}).
\]
Brackets mean Taylor coefficients, including factorial denominators. If $P_j$ is not a singleton, stop. Otherwise write $P_j=\{u_j\}$ and set
\[
 c_j=c_{j-1}+t^j u_j,\qquad
 I_j=\operatorname{arg\,max}_{i\in I_{j-1}}(a_i u_j+q_{j,i}).
\]
All tied rows are retained. At order three, for example,
\[
 q_{3,i}=D^2f_i(0)[v,u_2]+\tfrac16 D^3 f_i(0)[v,v,v].
\]
The mixed term would disappear if one repeatedly expanded only along $tv$.

\begin{thm}\label{higher}
At every reached step $j$,
\[
 d_H\left((Z_t-c_{j-1}(t))/t^j,\ P_j\right)=o(1).
\]
The error is $O(t)$ if the derivatives of order $j$ are locally Lipschitz. If the first nonsingleton occurs at $r$, then
\[
 \operatorname{diam}Z_t\sim t^r\operatorname{diam}P_r .
\]
Every nonempty compact subset of $Z_t$ can then be selected by a common correction of slope $O(t)$ and amplitude $O(t^{r+1})$. If every step through $r$ is a singleton, the diameter is $o(t^r)$ and amplitude $o(t^{r+1})$ suffices.
\end{thm}

\head{Why the recursion stays well defined}
At a unique minimum of an affine maximum the tied rows surround zero in their interior hull. Otherwise a nonzero direction makes all their increments nonpositive, violating uniqueness or minimality along a short segment. Thus each retained family gives positive linear growth and compact nonempty solution sets at the next step.

\newpage
\section{Proof of the successive limits}
The base case is Theorem \ref{zoom}. Suppose the construction reaches order $j>2$. Put $c=c_{j-1}$ and $I=I_{j-1}$. By induction every $x\in Z_t$ satisfies $x=c+o(t^{j-1})$ uniformly. Each removed index first lost by a strictly positive coefficient at some order $k<j$. Relative to any surviving index its deficit at $c$ is $d_i t^k+o(t^k)$ with $d_i>0$, since later center corrections begin at order $k+1$. Bounded derivatives preserve that strict loss at all these $x$ and on each fixed rescaled ball $c+t^j w$.

\head{Bounding the next displacement}
At $c$ all surviving branches agree through order $j-1$. Denote their common Taylor polynomial through that order by $B(t)$. For $u=x-c$ one has uniformly
\[
 g_i(x,t)=B(t)+a_i u+O(t^j)+O(t)\|u\|\qquad(i\in I).
\]
The last estimate uses $c=O(t)$ and $u=o(t^{j-1})$. At a candidate, averaging over the tied rows with balancing weights cancels $a_i u$. Taking the maximum instead gives a lower bound $B(t)+\beta_I\|u\|-O(t^j)-O(t)\|u\|$ for some $\beta_I>0$. Comparison gives $\|u\|=O(t^j)$.

\head{Recovering the limit}
On a fixed ball containing all rescaled candidates and $P_j$ with margin one put
\[
 p_{t,i}(w)=t^{-j}\big(g_i(c+t^j w,t)-B(t)\big)-a_i w,\qquad i\in I.
\]
This vector converges uniformly to $q_j$, with error $O(t)$ under the stated Lipschitz hypothesis. Its derivative in $w$ is $Df_i(c+t^j w)-a_i=O(t)$ row by row. As in Section 17, the candidate condition is exactly $w\in P_I(p_t(w))$, with $P_I$ using only rows in $I$. The projection iteration there applies with the constant for these rows. Both directed distances are bounded by twice that constant times the uniform height error. This proves the induction.

For the amplitude assertion, Section 18 bounds the difference of any two candidate values by $Ct$ times their distance. One candidate minimizes $M_t$. The cone formula there therefore applies with $\Delta\le Ct\operatorname{diam} Z_t$ and, for instance, $\eta=t^{r+2}$. This also proves the little-oh claim.\hfill$\square$

\newpage
\section{A coefficient for the selection cost}
Suppose $P_r$ is the first nonsingleton and the branches are $C^{r+1}$. Use the last step of Section 21 with $j=r$ (for $r=2$ take $B=0$). Then
\[
 p_{t,i}(w)=q_{r,i}+t d_i(w)+o(t),\qquad
 d_i(w)=[t^{r+1}]g_i(c_{r-1}(t),t)+D^2 f_i(0)[v,w].
\]
The remainder is uniform for bounded $w$. Define
\[
 \Lambda=\{\lambda\ge0:\ \sum_{i\in I}\lambda_i=1,\
 \sum_{i\in I}\lambda_i a_i=0\},\quad
 \Lambda_*=\operatorname{arg\,max}_{\lambda\in\Lambda}\lambda\cdot q_r,
 \qquad D(w)=\max_{\lambda\in\Lambda_*}\lambda\cdot d(w).
\]
Here $D(w)$ denotes a scalar function, distinct from the domain $D$.

\begin{prop}\label{price}
For sufficiently large fixed $K$, the infimal amplitude $A_t$ to select all of $Z_t$ with slope at most $Kt$ satisfies
\[
 \lim_{t\downarrow0}\frac{A_t}{t^{r+1}}
 =\tfrac12\left(\max_{P_r}D-\min_{P_r}D\right).
\]
\end{prop}
\begin{proof}
The affine minimum value $m_I(p)$ is $\max_{\lambda\in\Lambda}\lambda\cdot p$. Every weighted average gives a lower bound, and weights balancing the tied rows at a minimum give equality. The polytope has finitely many vertices: each extreme point has independent support columns $(a_i,1)$, since a dependence would allow two opposite perturbations. Vertices losing strictly at $q_r$ stay below the maximum uniformly for bounded $w$ and small $t$. Thus
\[
 m_I(p_t(w))=m_I(q_r)+tD(w)+o(t).
\]
At a rescaled candidate the fixed point identity gives exactly $M_t(c+t^r w)=B(t)+t^r m_I(p_t(w))$. Continuity of $D$ and the two-sided convergence in Theorem \ref{higher} give convergence of both extrema after centering and scaling. Their difference divided by two is the infimum by Section 18.
\end{proof}
The positional spread and its selection cost can have different leading behavior. If $D$ is constant the cost is smaller than order $t^{r+1}$ even when $P_r$ has positive diameter.

\newpage
\section{An analytic dichotomy and smooth flatness}
\begin{prop}
For real analytic branches near zero, either a first nonsingleton occurs at a finite order, or $Z_t$ is a singleton on an analytic curve for all sufficiently small positive $t$.
\end{prop}
\begin{proof}
Suppose every step is a singleton. The nested nonempty index sets stabilize at a family $I_*$ because $J$ is finite. The rows of $I_*$ surround zero, so choose a reference and $n$ independent row differences from this family. Equating the corresponding branches to the reference gives $n$ analytic equations with invertible spatial derivative at zero. The analytic implicit function theorem gives a unique local analytic solution $x(t)$ with $x(0)=0$.

For every $j$, $c_j$ solves these equations through degree $j$, since the chosen rows survive every test. Invertibility gives uniqueness of each successive Taylor coefficient, so $x(t)$ has these truncations. Every remaining difference within $I_*$ vanishes to all orders along $x(t)$ and therefore vanishes identically. Each discarded index has a strictly negative first difference relative to the reference for small positive $t$. Thus $x(t)$ is a candidate.

For small $t$ the rows of $I_*$ give a uniform radial growth bound from $x(t)$ throughout a fixed small ball, by continuity of derivatives and their positive centered radius. This forces uniqueness even after any common perturbation of sufficiently small slope and amplitude, by localization. Alternatively, a second candidate $y$ would give $M_t(x(t))\ge M_t(y)-O(t)\|x(t)-y\|$ by Section 18, contradicting that radial bound.
\end{proof}

\head{No uniform order cutoff}
For any integer $r\ge2$ replace $x^2$ in the first example of Section 19 by $x^r$ inside the absolute-residual maximum, retaining $xy$. For $t>0$ the first spread is the segment $x=t$, $|y|\le t^r$. Indeed the last pair ties only at $y=0$, where $-x^r<|x-t|$ locally (also for negative $x$). The first pair therefore determines the candidates. Their values are $ty$, giving $A_t=t^{r+1}$ and forcing slope at least $t$. Without $xy$ the same segment costs zero.

\head{Smooth exception}
Using instead $\phi(x)=\exp(-1/x^2)$ for $x\ne0$, $\phi(0)=0$, with no $xy$, gives diameter $2\phi(t)>0$. Every derivative at zero vanishes for $\phi$, since its derivatives off zero are polynomial multiples in $1/x$ of the same exponential. Every finite test agrees with the translated square.

\newpage
\section{An example with moving centers and a lost row}
On $[-1/4,1/4]^2$ consider the five branches represented by
\[
 M_t(x,y)=\max\{|x+x^2-t|,\ |y-x^2|-x^2y,\ -x^2\}+xy .
\]
The active gradients at zero are the two signed coordinate pairs and a zero row. The first term is at least $|x|\,3/4$ at $t=0$ before the common term, so the minimum is isolated at zero. Let $u>0$ solve $u+u^2=t$. The zero row cannot maximize for $t>0$, and the second signed pair cannot tie at the top: at $y=x^2$ its value before the common term is $-x^4$. Balance requires the first pair. Hence
\[
 Z_t=\{u\}\times
 \left[\frac{u^2}{1+u^2},\frac{u^2}{1-u^2}\right].
\]
The fifth row first loses at order two. For the other rows the common term $xy$ shifts all heights equally and may be omitted in the positional calculation. The recursion gives
\[
 \begin{array}{c|c|c}
 j & q_j\ \text{without the common term} & P_j\\\hline
 2 &(1,-1,-1,1,-1)&\{(-1,1)\}\\
 3 &(-2,2,2,-2)&\{(2,-2)\}\\
 4 &(5,-5,-6,4)&\{-5\}\times[4,6]
 \end{array}
\]
Indeed $u=t-t^2+2t^3-5t^4+O(t^5)$ by substitution. The two endpoint ordinates are $t^2-2t^3+4t^4+O(t^5)$ and $t^2-2t^3+6t^4+O(t^5)$. This checks the predicted interval independently of the coefficient recursion.

\head{Cost}
On $Z_t$ the objective is $uy$. Its oscillation gives
\[
 \operatorname{diam}Z_t=\frac{2u^4}{1-u^4},\qquad
 A_t=\frac{u^5}{1-u^4}.
\]
At order four the maximizing weights in Section 22 put half on each of the first two rows. Their average leaves precisely the common term, so $D(w)$ equals $w_y$ plus a constant. The predicted cost coefficient is $(6-4)/2=1$, agreeing with the exact formula. The example uses both changes of center and deletion of a losing row.

\newpage
\section{When the leading cost vanishes}
Assume the setting of Section 22, $C^{r+2}$ regularity and $D\equiv D_0$ on $P_r$. Keep $t>0$. The leading cost vanishes, but motion of the candidate set can contribute at the next order. On the fixed rescaled box of interest write
\[
 p_t(w)=q_r+t d(w)+t^2 e(w)+o(t^2),\qquad
 e_i(w)=[t^{r+2}]g_i(c_{r-1}(t)+t^r w,t).
\]
Taylor expansion gives a uniform remainder. Here $d$ is affine and $e$ is at most quadratic in $w$, since $3r>r+2$. Let $V$ be the vertices of $\Lambda_*$ and put
\[
 l_\lambda(w)=\lambda\cdot d(w)-D_0,\qquad
 E_\lambda(w)=\lambda\cdot e(w).
\]
On $P_r$ all $l_\lambda\le0$ and their maximum is zero. Denote the true rescaled set by $S_t=(Z_t-c_{r-1})/t^r$.

\begin{thm}\label{next}
The limit $A_t/t^{r+2}$ exists and equals $(U-B_*)/2$, where the two numbers are given by the finite family of compact optimization problems in Section 26. In particular $A_t=O(t^{r+2})$. The coefficient can be positive even when all $E_\lambda$ vanish on $P_r$.
\end{thm}

\head{An affine approximation to the moving set}
Use a fixed closed box containing $P_r$ and all $S_t$ with margin one. Inside this box define
\[
 T_t=\{w:w\in P_I(q_r+t d(w))\}.
\]
Then $d_H(S_t,T_t)=O(t^2)$. Indeed both sets lie within $O(t)$ of $P_r$ by the uniform bound in Section 17. Starting at a fixed point of either map, project successively using the other map as in Section 17. The first step is $O(t^2)$ by the uniform height difference. The ratio bound is $O(t)$ for both maps. Iterates remain in the box, giving the claim.

The value $m_I(p_t(w))$ has Lipschitz constant $O(t)$ on the box, so its extrema change by $O(t^3)$ on replacing $S_t$ by $T_t$. The second-order term $e$ must still be retained in the value. By the vertex argument of Section 22, after subtracting $m_I(q_r)+tD_0$ and dividing by $t^2$, the resulting function is uniformly
\[
 F_t(w)=\max_{\lambda\in V}\{l_\lambda(w)/t+E_\lambda(w)\}+o(1).
\]

\newpage
\section{Two extrema on moving polytopes}
For each balanced subset of $I$, impose that all its indices maximize $a_iw+q_{r,i}+t d_i(w)$. These are linear equalities and weak inequalities in $w$. Intersect with the box. Their finite union is $T_t$ by the frozen balance test.

Each nonempty piece, for all sufficiently small positive $t$, has a list of vertices $z_j(t)=z_j^0+t z_j^1+O(t^2)$ with fixed labels. Indeed enumerate all square independent active systems, including box faces. Ignore identically singular systems. The other determinants and feasibility tests have constant signs near zero on the positive side after clearing denominators. The resulting bounded rational functions have removable singularities at zero. Every vertex is obtained this way since its active normals span the space. A bounded polyhedron is the convex hull of its vertices, as one sees by splitting nonvertices along feasible lines until the active rank increases. Empty pieces can therefore be discarded.

For each piece use its coefficient simplex $\Delta$ and write $z^k(\theta)=\sum_j\theta_j z_j^k$, $k=0,1$. The limiting image lies in $P_r$. Put
\[
 L_\lambda(\theta)=l_\lambda(z^0(\theta)),\quad
 G_\lambda(\theta)=Dl_\lambda\, z^1(\theta)+E_\lambda(z^0(\theta)),\quad
 V_0=\{\lambda\in V:L_\lambda\equiv0\text{ on }\Delta\}.
\]
Each $L_\lambda$ is affine and nonpositive. At an interior point of the simplex in its affine hull at least one vanishes, and any such function vanishes identically. Thus $V_0$ is nonempty, including for a one-point simplex. Define
\[
 U=\max_{\rm pieces}\ \max_{\theta\in\Delta}
       \max_{\lambda:L_\lambda(\theta)=0}G_\lambda(\theta),\qquad
 B_*=\min_{\rm pieces}\ \min_{\theta\in\Delta}
       \max_{\lambda\in V_0}G_\lambda(\theta).
\]
\head{Proof of Theorem \ref{next}}
On the simplex the expression of Section 25 is $\max_\lambda(L_\lambda/t+G_\lambda)+o(1)$ uniformly. For a maximizing sequence pass to a fixed piece, a converging parameter and a fixed maximizing vertex of $\Lambda_*$. Its $L_\lambda$ must vanish at the limit. Nonpositivity gives the upper bound $U$, attained in the limit by fixing the maximizing parameter. Keeping only $V_0$ gives the lower bound $B_*$. Approach a minimizing parameter by fixed relative interior points, taking $t\downarrow0$ first at each point. Only $V_0$ survives there. Continuity gives the reverse bound. Section 18 now gives the stated half difference.\hfill$\square$

\newpage
\section{Motion, boundary ties and delayed costs}
\head{Motion alone contributes}
On a small square about zero consider
\[
 M_t(x,y)=\max(|x-t-xy|,|y|-x^2)+x^2 .
\]
At $t=0$ the origin is the unique minimum. For $t>0$ the second pair cannot tie at the top at $y=0$. Thus candidates satisfy $x=t/(1-y)$ and $|y|\le x^2$. In the rescaled coordinates $x=t+t^2 w_x$, $y=t^2 w_y$, the first spread is $P_2=\{0\}\times[-1,1]$. The unique optimal weights average the first pair. Hence $D(w)=2w_x$ vanishes on $P_2$, and the weighted second term $w_x^2$ vanishes there too. Nevertheless on the candidates
\[
 w_x=t w_y/(1-t^2w_y),\qquad
 M_t=x^2=t^2+2t^4w_y+O(t^6).
\]
The limiting range of $w_y$ is $[-1,1]$, so $A_t/t^4\to2$. Freezing the set would give zero.

\head{A tie visible at an endpoint}
Now take
\[
 M_t(x,y)=\max(|x-t|,|y|-x^2,xy-x^3+x^4).
\]
Again $P_2=\{0\}\times[-1,1]$. The optimal weights have two vertices: the first pair average and the last row alone. Their first corrections on $P_2$ are $0$ and $w_y-1$. The two first-order corrections agree only at the upper endpoint. At $(t,t^2)$ the last row attains $t^4$ and balances by itself. At $(t,0)$ the minimum is zero.

To bound the maximum on $Z_t$, positive values require the last row to maximize, since balance otherwise requires an opposite pair. Put $m=M_t>0$. Then $|y|-x^2\le m$ and $m=x(y-x^2)+x^4\le xm+x^4$ as $x=t+O(t^2)>0$. Thus $m\le x^4/(1-x)$ and $A_t/t^4\to1/2$.

\head{No fixed delay}
For $\max(|x-t|,|y|-x^r)+x^k y$ with integers $r,k\ge2$ on a sufficiently small square, the candidate segment of Section 23 is unchanged. The amplitude infimum is exactly $t^{r+k}$ by the endpoint values. Removing the common term gives zero cost. Cancellation at one or more orders does not establish zero cost.

\newpage
\section*{Relation to stability and perturbation theory}
\head{Sharpness and persistence}
Kro\'o and Pinkus [1, Section 3] relate strong uniqueness to local Lipschitz estimates for best approximation. Uderzo [6, Proposition 2] characterizes local sharp minima by persistence under a class of perturbations. For a single common error the subcritical result of Section 4 follows directly from linear growth. We use that comparison as background. Theorem \ref{main} instead permits independent offsets, tests strict growth at ordered pairs for each balancing basis, and compares the minimizers of two spatially varying error fields. Its threshold concerns uniqueness even when the point moves.

\head{Affine data and moving heights}
For constant offsets a finite affine maximum is an epigraph linear program. The exact optimal-set modulus for finite canonical perturbations under the stability hypotheses of [5] and the global right-hand-side estimates of Camacho et al.\ [7] are close comparisons. Our $K$ measures only the position component in its specified norm. Projecting a solution pair can change the constant. For example with $\max(4x,-4x)$, offsets $(b_1,b_2)$ give $x=(b_2-b_1)/8$ and value $(b_1+b_2)/2$. The position modulus is $1/4$ while the joint modulus in the maximum norm is one. This distinction alone is elementary. The separate slope bounds in (E) allow nonconvex perturbed branches.

\head{Tools versus conclusions}
The uniform polytope bound of Section 17 is a Hoffman-type estimate. The projection iterations there and in Section 25 use the stability mechanism for set-valued contractions studied by Lim [8]. We include direct proofs and do not claim either principle as new. Likewise Proposition \ref{exacttarget} uses the classical Lipschitz extension formula [3] with a cap. Its strict comparison outside the target records precisely when extra minimizers are excluded.

\head{Which set is expanded?}
Bonnans and Shapiro [9] review expansions of optimal values and approximate solutions in parametric optimization. Here the object in Sections 16--27 is the full set of positions attainable by a further common perturbation. Section 19 shows why the uncorrected optimizer alone can miss the limiting interval. The proposed contribution is the combination of frozen balance, successive rescaling of this set, and the cost of selecting it, including the moving-set and boundary terms after cancellation. These comparisons do not establish priority.
\newpage
\section{Conclusions}
The uniqueness threshold and the displacement modulus measure different effects of branch errors. Under (N), tightening the relative slope bound improves the modulus. As long as independent offsets remain available, this tightening leaves the uniqueness threshold unchanged. In the nine-variable example the modulus stays finite up to the loss of uniqueness. That calculation concerns a local minimum in a specified norm.

With constrained offsets and a common correction, the choice of target matters. A correction that makes every candidate optimal may have to move the objective values at both ends of a shrinking interval. Its least amplitude is half the range of the objective on the candidate set, provided the common slope budget is sufficient. For translation offsets, the first spread and this amplitude can occur at different orders. Motion of the candidate set and ties confined to its boundary can both affect the coefficient after cancellation.

The common correction is allowed to be nonsmooth. Whether the same targets are attainable by perturbing a single analytic input remains open here. A singleton limit at one finite order does not certify uniqueness.

\head{Reproducibility}
Run \texttt{python3 anc/replay.py} in the source archive to verify the manifest and regenerate the eight standard outputs in temporary storage. Add \texttt{--flint} to regenerate the Taylor intervals with python-flint 0.9.0. The script \texttt{degenerate.py} checks the explicit segment and the three constant-offset examples at selected scales. The script \texttt{constraints.py} enumerates the affine ties in Section 15 and checks the nonlinear examples. The script \texttt{quadratic.py} tests the examples of Section 19 and a moving interval with nonzero rescaling error. The script \texttt{orders.py} checks the higher-order examples and computes the moving-center coefficients. The script \texttt{cancel.py} checks the three mechanisms in Section 27. These finite tests illustrate the proofs.

\head{Scope of the checks}
The additional script \texttt{audit.py} compares segment distances with basis radii on 4,512 planar families. It also solves the interpolation systems at all sign corners for 112 balancing triangles. On a three-point metric space it enumerates half-integer corrections in 1,792 cases and checks both the feasibility and the attainment assertions of Proposition \ref{exacttarget}. These are finite checks of examples. They do not certify the general proofs or replace independent review.

\noindent \head{AI assistance}
OpenAI ChatGPT and Codex were used extensively in developing the mathematical arguments, drafting and revising the text, and writing and running verification code. The checks reported here are internal. No independent replication or peer review is claimed.
\end{document}